\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}

\newcommand{\T}{{}^{\top}}
\newcommand{\dd}{\,\mathrm d}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\newcommand{\cF}{\mathcal F}
\newcommand{\cU}{\mathcal U}
\newcommand{\vh}{\hat v}

\newcommand{\best}{S^*_\kappa}
\newcommand{\rstar}{\rho_*}

\title{Small Gaussian Embeddings:\\Which Latents Are Kept, With and Without a Learned Predictor}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
LeJEPA trains an encoder such that the embeddings of two consecutive observations are close while the embedding is standard normal. In a world with $N$ independent normal latent variables with the persistences $\rho_1\ge\dots\ge\rho_N$, we ask which latent variables an optimal embedding with $M\le N$ coordinates keeps, and whether nonlinear encoders can be better than linear ones. The best linear encoders keep the $M$ most persistent latent variables, up to ties and a rotation. For exactly normal embeddings we determine, apart from one boundary, when they are locally optimal among all measurable encoders. For $M\ge2$ they are strict local optima if $\rho_M>\rho_1(2\rho_1-1)/(2-\rho_1)$, and they are not local optima if $\rho_M$ is smaller than this value. The latent variables that are left out do not change this boundary. With a learned nonlinear predictor the same holds with $\rho_i^2$ in place of $\rho_i$, so the predictor makes the unstable region smaller, but only slightly for persistent latent variables. Under a stronger explicit condition the best linear encoders are the only global optima. Between the two conditions the global question stays open in general. For $M=N$ we also give a version for controlled worlds with actions.
\end{abstract}

\section{Introduction}

LeJEPA \cite{lejepa} trains an encoder such that the embeddings of two consecutive observations are close, while a penalty, SIGReg, keeps the embedding close to a standard normal law. In a world with $N$ independent normal latent variables and an embedding with $N$ coordinates, the optimal encoders recover the latent variables up to a rotation if all of them have the same persistence \cite{world}. For different persistences the linear encoders can stop being locally optimal, and the threshold is known for an embedding of the same size \cite{fast}. Two cases go beyond this. For an embedding with $M<N$ coordinates it is stated as open in \cite[Section 6.5]{world} which subspace is kept and when the system resorts to superposition. The second case is a learned nonlinear predictor.

We treat both for exactly normal embeddings and at the level of exact optima. Which nonlinear encoder is the best one if the linear ones fail stays open.

\paragraph{Results.} Let $\rstar(r)=\frac{r(2r-1)}{2-r}$.
\begin{itemize}
\item \emph{Local optimality} (Theorems \ref{thm:local} and \ref{thm:unstable}). For $M\ge2$ the best linear encoders are strict local optima among all measurable encoders if $\rho_M>\rstar(\rho_1)$, and not local optima if $\rho_M<\rstar(\rho_1)$. The boundary does not depend on the latent variables that are left out.
\item \emph{Global optimality} (Theorem \ref{thm:global}). Under a stronger condition, for example $\rho_M\ge\max(\rho_1\rho_2,2\rho_1^2-\rho_1)$, they are the only optimal encoders.
\item \emph{Learned predictor} (Theorem \ref{thm:pred}, Corollary \ref{cor:pred}). If a nonlinear predictor is trained with the encoder, all this holds with $\rho_i^2$ in place of $\rho_i$. The unstable region becomes smaller. At $\rho_1=0.9$ the boundary for $\rho_M$ moves from $0.6545$ to $0.6496$.
\item \emph{Actions} (Theorem \ref{thm:act}). For $M=N$ the results extend to controlled linear worlds.
\end{itemize}

\paragraph{Previous work.} Let $M=N$ first. For distinct persistences the constraint on the tangent vectors, the decomposition of the second variation into finite blocks and its meaning for smooth curves are in \cite[Appendix B.5]{aniso}, for a diagonal linear predictor with arbitrary positive weights, which includes the identity predictor. The closed form $\rstar$ of the threshold, the unstable field and the core of the proof of Lemma \ref{lem:quad} are due to \cite[Theorem 2]{fast}. For $M=N=2$ and the identity predictor \cite{fast} also settles the global question on a large range: the linear encoders are the only optima for $\rho_2\ge2\rho_1^2-\rho_1$ \cite[Proposition 2]{fast}, and even for $\rho_2\ge\frac15\bigl(4(2\rho_1^2-\rho_1)+\rstar(\rho_1)\bigr)$ if $\rho_1>\frac12$ \cite[Theorem 3]{fast}, and strict local optimality over measurable encoders is shown there down to $\rstar(\rho_1)$. The half-space argument of Lemma \ref{lem:half} is from the proof of that Proposition 2. For every $N$ a version of Theorem \ref{thm:global} with the constant 4 in (ii) is \cite[Proposition 1]{fast}. With an additional penalty strict local optimality over measurable encoders is \cite[Theorem 11]{fast}, whose proof uses normalized differences and a weak limit like our proof of Theorem \ref{thm:local}. With a learned nonlinear predictor the linear encoders are the only optima for $\kappa_N>\kappa_1^2$ \cite[Theorem 1]{control}, and the inequalities at the beginning of the proofs of Theorems \ref{thm:pred} and \ref{thm:act} are the first step in the proof of \cite[Lemma 2]{control}. For equal persistences the recovery up to rotations is \cite[Theorem 1]{world}, extended to other latent spaces in \cite[Theorem 4.3]{beyond}.

For $M<N$ embeddings with identity covariance are treated in \cite[Theorem 1]{fast}. For $M=1$ and $N=2$ with a free predictor the optimal codes are described in \cite[Proposition 9]{fail}.

New here to our knowledge are the case $2\le M<N$ under exact normality, the strict local statement over all measurable encoders without a further penalty for every $M\ge2$ apart from $M=N=2$, Theorem \ref{thm:global} with the weaker conditions apart from $M=N=2$, and the local boundary for learned nonlinear predictors.

\section{Setting}

Let $z\sim N(0,I_N)$ and $z_i'=\rho_iz_i+\sqrt{1-\rho_i^2}\,\eta_i$ with independent standard normal $\eta_i$ and persistences $1>\rho_1\ge\dots\ge\rho_N>0$. An encoder is a measurable map $h:\R^N\to\R^M$, $1\le M\le N$, and $\cF$ is the set of encoders with $h(z)\sim N(0,I_M)$. All norms and scalar products of functions are those of $L^2$ for the law of $z$.

\paragraph{Identity predictor.} The loss is $\E|h(z')-h(z)|^2=2M-2S_\rho(h)$ with $S_\rho(h)=\E\langle h(z'),h(z)\rangle$.

\paragraph{Learned predictor.} The best measurable predictor $f$ leaves the loss $\E|h(z')-f(h(z))|^2=M-J(h)$ with $J(h)=\E\,\bigl|\E[h(z')\mid h(z)]\bigr|^2$.

\paragraph{Notation.} Let $H_\alpha$, $\alpha\in\mathbb N_0^N$, be the products of the normalized Hermite polynomials. For weights $\kappa=(\kappa_1\ge\dots\ge\kappa_N)$ in $(0,1)$ let $T_\kappa$ be the operator with $T_\kappa H_\alpha=\kappa^\alpha H_\alpha$, $\kappa^\alpha=\prod_i\kappa_i^{\alpha_i}$, and
\[
S_\kappa(h)=\sum_{i\le M}\langle h_i,T_\kappa h_i\rangle .
\]
For $\kappa=\rho$ this is $S_\rho$ as above, as $(T_\rho f)(z)=\E[f(z')\mid z]$. Put $\Lambda=\diag(\kappa)$ and
\[
r=\kappa_1,\qquad s=\kappa_M,\qquad\best=\kappa_1+\dots+\kappa_M .
\]
Let $\cU$ be the set of $M\times N$ matrices $U$ with $UU\T=I$ and $\tr(U\Lambda U\T)=\best$, and $\mathrm{dist}(h)=\min_{U\in\cU}\|h-Uz\|$. The set $\cU$ depends only on the ties among the $\kappa_i$. So it is the same for $\kappa=\rho$ and for $\kappa=\rho^2:=(\rho_i^2)_i$. We write $A=\{1,\dots,M\}$, $B=\{M+1,\dots,N\}$, $z_A=(z_i)_{i\in A}$ and $T=T_\kappa$. $T$ is self-adjoint with $0\le T\le1$, and compact since $\kappa^\alpha\to0$.

\begin{proposition}[Linear encoders]\label{prop:lin}
$Uz$ is in $\cF$ if and only if $UU\T=I$. The set $\cU$ consists of those $U$ with $UU\T=I$ whose row space contains every $e_i$ with $\kappa_i>\kappa_M$ and lies in the span of the $e_i$ with $\kappa_i\ge\kappa_M$. If all $\kappa_i$ are equal, then $S_\kappa(h)\le\best$ on $\cF$ with equality only for linear $h$.
\end{proposition}
\begin{proof}
The first statement follows from $Uz\sim N(0,UU\T)$. For the projector $\Pi=U\T U$ of rank $M$ we have $0\le\Pi_{ii}\le1$ and $\sum_i\Pi_{ii}=M$, so
\[
\tr(\Pi\Lambda)-\best=-\sum_{i\in A}(\kappa_i-s)(1-\Pi_{ii})-\sum_{b\in B}(s-\kappa_b)\Pi_{bb}\le0,
\]
with equality if and only if $\Pi_{ii}=1$ for $\kappa_i>s$ and $\Pi_{ii}=0$ for $\kappa_i<s$. For a projector, $\Pi_{ii}=1$ means that $e_i$ is in its range, and $\Pi_{ii}=0$ that $e_i$ is orthogonal to it. If all $\kappa_i$ are equal to $\kappa_1$, then $\kappa^\alpha\le\kappa_1$ for $\alpha\ne0$, strictly for $|\alpha|\ge2$, and $\E h=0$.
\end{proof}

So if $\kappa_M>\kappa_{M+1}$, the best linear encoders keep the $M$ most persistent latent variables up to a rotation, and the others do not enter.

\paragraph{Symmetry.} For $O\in O(M)$ and $R\in O(N)$ with $R\Lambda=\Lambda R$ the map $h\mapsto Oh(R^{-1}\,\cdot)$ preserves $\cF$, $S_\kappa$ and $\mathrm{dist}$. Every $U\in\cU$ has the form $O[I\ 0]R$ with such $O$ and $R$: rotate the eigenspace $\{\kappa_i=s\}$ by $R$ such that the row space becomes the span of $e_1,\dots,e_M$.

\section{Local optimality}

\begin{theorem}[Strict local optima]\label{thm:local}
Let $M=1$, or $M\ge2$ and $\kappa_M>\rstar(\kappa_1)$. There are $c,\delta>0$ that depend on $\kappa$ and $M$ only such that $S_\kappa(h)\le\best-c\,\mathrm{dist}(h)^2$ for every $h\in\cF$ with $\mathrm{dist}(h)<\delta$.
\end{theorem}

\begin{theorem}[Instability]\label{thm:unstable}
Let $M\ge2$ and $\kappa_M<\rstar(\kappa_1)$. For every $U\in\cU$ and $\varepsilon>0$ there is an $h\in\cF$ with $\sup_z|h(z)-Uz|<\varepsilon$ and $S_\kappa(h)>\best$. It can be chosen as $h=O\,\Phi((Rz)_A)$ with $U=O[I\ 0]R$ as above and a smooth diffeomorphism $\Phi$ of $\R^M$.
\end{theorem}

So for every $N\ge M$ the boundary is $\kappa_M=\rstar(\kappa_1)$. For $\kappa_1\le\frac12$ the best linear encoders are always strict local optima.

For the proof of Theorem \ref{thm:local} let $h\in\cF$ and $g=h-z_A$. Since $\E h_i^2=1$ and $(T-\kappa_i)z_i=0$,
\begin{equation}\label{eq:id}
S_\kappa(h)-\best=\sum_{i\in A}\langle h_i,(T-\kappa_i)h_i\rangle=\sum_{i\in A}\langle g_i,(T-\kappa_i)g_i\rangle .
\end{equation}

\begin{lemma}[Tangent vectors]\label{lem:tangent}
Let $h_k\in\cF$, $g_k=h_k-z_A$, $t_k=\|g_k\|\to0$, $t_k>0$, and let $g_k/t_k\to v$ weakly, $v_i=\sum_\alpha\vh_{i,\alpha}H_\alpha$. Then for all $\beta\in\mathbb N_0^M$, $\beta\ne0$,
\begin{equation}\label{eq:tangent}
\sum_{i:\beta_i\ge1}\sqrt{\beta_i}\,\vh_{i,(\beta-e_i,0)}=0 .
\end{equation}
\end{lemma}
\begin{proof}
For $\varphi\in C_c^\infty(\R^M)$ we have $0=\E\varphi(h_k)-\E\varphi(z_A)=\E\langle\nabla\varphi(z_A),g_k\rangle+O(t_k^2)$. Divided by $t_k$ this gives $\E\langle\nabla\varphi(z_A),v\rangle=0$. By a smooth cutoff this extends to polynomials. Take $\varphi=H_\beta$ and use $\partial_iH_\beta=\sqrt{\beta_i}\,H_{\beta-e_i}$.
\end{proof}

\begin{lemma}[Quadratic form]\label{lem:quad}
Let $v$ satisfy \eqref{eq:tangent}, let $Q(v)=\sum_{i\in A}\langle v_i,(T-\kappa_i)v_i\rangle$, and let $M=1$ or $\kappa_M>\rstar(\kappa_1)$. Then $Q(v)\le0$, with equality if and only if $v=Kz_A+Lz_B$ with an antisymmetric $K$ and with $L_{ib}=0$ unless $\kappa_i=\kappa_b=\kappa_M$.
\end{lemma}
\begin{proof}
We have $Q(v)=\sum_{i,\alpha}(\kappa^\alpha-\kappa_i)\vh_{i,\alpha}^2$.

\emph{Modes with $\alpha_b\ge1$ for some $b\in B$} do not occur in \eqref{eq:tangent}. Here $\kappa^\alpha\le\kappa_b\le\kappa_M\le\kappa_i$. So they contribute at most 0, and 0 only if $\alpha=e_b$ and $\kappa_b=\kappa_M=\kappa_i$ or the coefficient vanishes. This gives $L$.

\emph{Modes in $A$ only.} For $\beta_i\ge1$ let $y_i=\sqrt{\beta_i}\,\vh_{i,\beta-e_i}$. Each pair $(i,\alpha)$ occurs once, with $\beta=\alpha+e_i$. For each $\beta$ the constraint is $\sum_iy_i=0$, and the contribution to $Q$ is
\[
Q_\beta=\sum_i\frac{c_i}{\beta_i}\,y_i^2,\qquad c_i=\frac{\kappa^\beta}{\kappa_i}-\kappa_i .
\]
If only one index is active, that is $\beta_i\ge1$ for one $i$ only, as for $\beta=e_i$, then $y=0$. For $M=1$ this is the case for every $\beta$. For $\beta=e_i+e_j$ with $i\ne j$ we have $y_i=-y_j$ and $c_i+c_j=0$, so $Q_\beta=0$. This gives $K$.

Now let at least two indices be active and $|\beta|=m+1\ge3$. We show $Q_\beta<0$ unless $y=0$. If $\beta_j\ge2$, then $\kappa^\beta<\kappa_j^2$ and $c_j<0$. Let $c_j\ge0$. Then $\beta_j=1$. For every other active $i$ the number $P_i=\kappa^\beta/(\kappa_j\kappa_i)$ satisfies $0<P_i\le p:=r^{m-1}<1$, and $\kappa_iP_i\ge\kappa_j$ since $c_j=\kappa_iP_i-\kappa_j$. So $\kappa_i>\kappa_j$ and $c_i=\kappa_jP_i-\kappa_i<0$. Hence at most one $c_j$ is nonnegative. If there is none, $Q_\beta<0$ for $y\ne0$. If $c_j=0$, then $Q_\beta=0$ forces $y_i=0$ for $i\ne j$ and then $y_j=0$. Let $c_j>0$. By the Cauchy-Schwarz inequality for $y_j=-\sum_{i\ne j}y_i$,
\[
Q_\beta\le(\sigma-1)\sum_{i\ne j}\frac{(-c_i)\,y_i^2}{\beta_i},\qquad\sigma=\sum_{i\ne j}\beta_i\,f(\kappa_i,P_i),\quad f(x,P)=\frac{xP-\kappa_j}{x-\kappa_jP} .
\]
For $x>\kappa_j$ and $0<P<1$ the function $f$ increases in $x$, since $\partial_xf$ has the sign of $\kappa_j(1-P^2)$, and in $P$, since $\partial_Pf$ has the sign of $x^2-\kappa_j^2$. So $f(\kappa_i,P_i)\le\frac{rp-\kappa_j}{r-\kappa_jp}$. As $\sum_{i\ne j}\beta_i=m$, the inequality $\sigma<1$ follows from
\[
\kappa_j>\tau_m:=\frac{r(mp-1)}{m-p},\qquad p=r^{m-1}.
\]
For $m=2$ we have $\tau_2=\rstar(r)<\kappa_M\le\kappa_j$. Let $m\ge3$. If $mp\le1$, then $\tau_m\le0$. Let $mp>1$. With $G=\sum_{k=1}^{m-2}r^k$ and $(1-r)G=r-p$ one finds
\begin{equation}\label{eq:G}
(2r-1)(m-p)-(mp-1)(2-r)=(1-r)\bigl[(m+1)G-(m-2)(1+p)\bigr].
\end{equation}
By the inequality of the arithmetic and the geometric mean $G\ge(m-2)x$ with $x=\sqrt p$. So the bracket is at least $(m-2)\bigl[(m+1)x-1-x^2\bigr]$. The concave function $(m+1)x-1-x^2$ is positive at $x=1$ and at $x=m^{-1/2}$, hence between them. So \eqref{eq:G} is positive and $\tau_m<\rstar(r)$. In all cases $\sigma<1$, and $Q_\beta=0$ forces $y=0$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:local}]
Otherwise there are $h_k\in\cF$ with $t_k=\mathrm{dist}(h_k)\to0$, $t_k>0$ and $S_\kappa(h_k)>\best-t_k^2/k$. The set $\cU$ is compact, so there is a nearest $U_k$, and by symmetry we may assume $U_k=[I\ 0]$. Let $g_k=h_k-z_A$ and $w_k=g_k/t_k$, and pass to a subsequence with $w_k\to v$ weakly.

\emph{Nearest point.} The curves $[I\ 0]e^{\epsilon K'}$ stay in $\cU$ if $K'$ is antisymmetric and acts inside $A$, or if $K'=E_{ib}-E_{bi}$ with $i\in A$, $b\in B$ and $\kappa_i=\kappa_b=\kappa_M$. Since the distance of $h_k$ to $Uz$ along these curves is minimal at $\epsilon=0$, $g_k$ is orthogonal to the fields $Kz_A$ with antisymmetric $K$ and, in the case of ties, $z_be_i$. These span the space $\mathcal N$ of the $v$ with equality in Lemma \ref{lem:quad}. So $v\perp\mathcal N$.

\emph{Limit.} By \eqref{eq:id}, $-\frac1k<\sum_i\langle w_{k,i},Tw_{k,i}\rangle-\sum_i\kappa_i\|w_{k,i}\|^2$. Since $T$ is compact, the first sum converges to $\sum_i\langle v_i,Tv_i\rangle$. Along a further subsequence $\|w_{k,i}\|^2\to\mu_i\ge\|v_i\|^2$ with $\sum_i\mu_i=1$. Hence $0\le Q(v)-\kappa_M(1-\|v\|^2)$. By Lemmas \ref{lem:tangent} and \ref{lem:quad} $Q(v)\le0$. So $\|v\|=1$ and $Q(v)=0$, and $v\in\mathcal N$. This contradicts $v\perp\mathcal N$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:unstable}]
By symmetry let $U=[I\ 0]$. For $\eta>0$ let $\psi(x)=-x_1e^{-\eta|x|^2/2}$ on $\R^2$ and
\[
V=(\partial_2\psi-x_2\psi,\,-\partial_1\psi+x_1\psi)=e^{-\eta|x|^2/2}\bigl((1+\eta)x_1x_2,\ 1-(1+\eta)x_1^2\bigr).
\]
$V$ and its derivatives are bounded, and $e^{-|x|^2/2}V$ is divergence free. So the flow $\phi_t$ of $V$ is complete and smooth and preserves the standard normal law. Let $\Phi_t$ act by $\phi_t$ on $(z_1,z_M)$ and as the identity on the other kept coordinates, and let $h_t=\Phi_t(z_A)$. Then $h_t-z_A=tV+O(t^2)$ uniformly, and by \eqref{eq:id}
\[
S_\kappa(h_t)-\best=t^2\bigl[\langle V_1,(T-r)V_1\rangle+\langle V_2,(T-s)V_2\rangle\bigr]+O(t^3).
\]
For $\eta\to0$ we have $V\to(z_1z_M,1-z_1^2)$ in $L^2$, and the bracket tends to $(rs-r)+2(r^2-s)=2r^2-r-(2-r)s$. This is positive exactly for $s<\rstar(r)$. Fix a small $\eta$ and then a small $t$.
\end{proof}

\section{Global optimality}

\begin{theorem}\label{thm:global}
Let $M=1$, or let $M\ge2$ and
\begin{enumerate}
\item[(i)] $\kappa_M\ge\kappa_1^2\kappa_2$,
\item[(ii)] $2\sum_{j\in A}(\kappa_i\kappa_j-\kappa_M)_+\le\kappa_i-\kappa_M$ for every $i\in A$.
\end{enumerate}
Then $S_\kappa(h)\le\best$ on $\cF$, with equality if and only if $h(z)=Uz$ almost surely with $U\in\cU$. Both conditions hold if $\kappa_M\ge\max(\kappa_1\kappa_2,2\kappa_1^2-\kappa_1)$, and for $M=2$ if $\kappa_2\ge2\kappa_1^2-\kappa_1$.
\end{theorem}

For $h\in\cF$ and $f\in L^2$ let $p(f)=|\E[hf]|^2$. This is the squared norm of the projection of $f$ onto the span of the orthonormal functions $h_1,\dots,h_M$. Put $p_\alpha=p(H_\alpha)$, and for $X=\langle u,z\rangle$ with $|u|=1$ put $D(X)=1-p(X)\ge0$, $D_i=D(z_i)$. Then $\sum_\alpha p_\alpha=M$, $p_0=0$ and $S_\kappa(h)=\sum_\alpha\kappa^\alpha p_\alpha$.

\begin{lemma}\label{lem:half}
For $X=\langle u,z\rangle$ with $|u|=1$ and the normalized Hermite polynomials $H_k$ in one variable, $\sum_{k\ge1}p(H_k(X))/k\le1$. Hence $p(H_2(X))\le2D(X)$, strictly if $D(X)>0$.
\end{lemma}
\begin{proof}
Let $\phi$ be the standard normal density and $b(t)=\E[h\,1_{X>t}]/\phi(t)$. For a unit vector $w$ the variable $Y=\langle w,h\rangle$ is standard normal, and $(Y-t)(1_{X>t}-1_{Y>t})\le0$. Both events have the same probability, so $\E[Y1_{X>t}]\le\E[Y1_{Y>t}]=\phi(t)$. Thus $|b(t)|\le1$. From $H_k(X)-H_k(0)=\sqrt k\int H_{k-1}(t)(1_{X>t}-1_{t<0})\dd t$, $\E h=0$ and the theorem of Fubini, $\E[hH_k(X)]=\sqrt k\int H_{k-1}b\,\phi\dd t$. Parseval's identity gives $\sum_kp(H_k(X))/k=\int|b|^2\phi\dd t\le1$. If $p(H_2(X))=2D(X)$, then $p(H_1(X))+\frac12p(H_2(X))=1$. So $b(t)=b_0+b_1t$ with $|b|=1$ almost everywhere, hence $b_1=0$ and $p(H_2(X))=0=D(X)$.
\end{proof}

\begin{lemma}\label{lem:mixed}
For $i\ne j$, $p(z_iz_j)\le2(D_i+D_j)$, strictly if $D_i+D_j>0$.
\end{lemma}
\begin{proof}
With $X_\pm=(z_i\pm z_j)/\sqrt2$ we have $z_iz_j=(H_2(X_+)-H_2(X_-))/\sqrt2$. So $p(z_iz_j)\le p(H_2(X_+))+p(H_2(X_-))\le2(D(X_+)+D(X_-))=2(D_i+D_j)$ by the parallelogram identity.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:global}]
For $M=1$ we have $\kappa^\alpha\le\kappa_1$ for $\alpha\ne0$, and equality in $S_\kappa(h)\le\kappa_1$ leaves only linear modes, as $\kappa^\alpha<\kappa_1$ for $|\alpha|\ge2$. Let $M\ge2$. Subtracting $s$ from every weight gives
\begin{equation}\label{eq:sum}
S_\kappa(h)-\best=-\sum_{i\in A}(\kappa_i-s)D_i-\sum_{b\in B}(s-\kappa_b)p_{e_b}+\sum_{|\alpha|\ge2}(\kappa^\alpha-s)p_\alpha .
\end{equation}
Modes with an index in $B$ have $\kappa^\alpha\le s$. Modes in $A$ of degree at least 3, other than $H_k(z_1)$, have $\kappa^\alpha\le\kappa_1^2\kappa_2\le s$ by (i).

Moreover $k(r^k-s)_+\le2(r^2-s)_+$ for $k\ge3$, strictly if $r^2>s$. This is clear if $r^2\le s$. If $r^2>s$, (ii) for $i=1$ gives $s\ge2r^2-r$. We need $kr^k-2r^2<(k-2)s$. For $r<\frac12$ the left side is negative, since $kr^{k-2}\le k2^{2-k}<2$. For $r\ge\frac12$ it is enough that $q(r)=kr^{k-1}+k-2-(2k-2)r<0$. This holds on $[\frac12,1)$, because $q$ is convex, $q(1)=0$ and $q(\frac12)=k2^{1-k}-1<0$.

With Lemmas \ref{lem:half} and \ref{lem:mixed}
\[
S_\kappa(h)-\best\le\sum_{i\in A}D_i\Bigl[2\sum_{j\in A}(\kappa_i\kappa_j-s)_+-(\kappa_i-s)\Bigr]\le0 .
\]

\emph{Equality.} First, $D_i=0$ whenever $\kappa_i>s$. Indeed, if $\kappa_i\kappa_j\le s$ for all $j\in A$, the bracket is $-(\kappa_i-s)<0$. Otherwise $r\kappa_i>s$, so $r^2>s$. For $i=1$ the strictness for $k\ge3$ forces $p(H_k(z_1))=0$ for $k\ge3$, and equality forces $p(H_2(z_1))=2D_1$, so $D_1=0$ by Lemma \ref{lem:half}. For $i\ge2$, $D_1=0$ and equality in Lemma \ref{lem:mixed} for $(1,i)$ force $D_i=0$.

Now let $|\alpha|\ge2$. If $\kappa^\alpha<s$, then $p_\alpha=0$ by \eqref{eq:sum}. If $\kappa^\alpha\ge s$, every active index $i$ has $\kappa_i>s$, so $z_i$ lies in the span of $h_1,\dots,h_M$. Any element $Y$ of this span is then jointly normal with these $z_i$, so $\E[Y\mid\text{those }z_i]$ is linear and $\E[YH_\alpha]=0$. So $p_\alpha=0$ for all $|\alpha|\ge2$, $h$ is linear, and Proposition \ref{prop:lin} applies.

\emph{Special cases.} If $\kappa_1\kappa_2\le s$, then (i) holds, and in (ii) only $(r^2-s)_+$ with $i=1$ can be nonzero. The condition is then $2(r^2-s)_+\le r-s$, which follows from $s\ge2r^2-r$. For $M=2$ we have $\kappa_1\kappa_2<\kappa_2=s$.
\end{proof}

\section{Learned predictors and actions}

\begin{theorem}[Learned nonlinear predictor]\label{thm:pred}
For $h\in\cF$ we have $J(h)\le S_{\rho^2}(h)$, with equality for $h=Uz$, $U\in\cU$, and for the encoders of Theorem \ref{thm:unstable}. Hence Theorems \ref{thm:local}, \ref{thm:unstable} and \ref{thm:global} hold for $J$ in place of $S_\kappa$ with $\kappa=\rho^2$. In particular, for $M\ge2$ the best linear encoders are strict local optima if $\rho_M^2>\rstar(\rho_1^2)$, and not local optima if $\rho_M^2<\rstar(\rho_1^2)$.
\end{theorem}
\begin{proof}
Given $z$, the vector $z'$ is independent of $h(z)$, so $\E[h(z')\mid h(z)]=\E\bigl[\E[h(z')\mid z]\bigm|h(z)\bigr]$. Hence
\[
J(h)\le\E\bigl|\E[h(z')\mid z]\bigr|^2=\sum_i\|T_\rho h_i\|^2=\sum_i\langle h_i,T_{\rho^2}h_i\rangle=S_{\rho^2}(h),
\]
with equality if and only if $\E[h(z')\mid z]$ is a function of $h(z)$ almost surely. Let $U=O[I\ 0]R\in\cU$. Since $R$ commutes with $\diag(\rho)$, the coordinates of $\tilde z=Rz$ evolve independently as those of $z$. So for $h=O\Phi(\tilde z_A)$ with an injective $\Phi$, $\E[h(z')\mid z]$ is a function of $\tilde z_A$ only, which is a function of $h(z)$. This covers both cases, and $J(Uz)=S^*_{\rho^2}$. Theorems \ref{thm:local} and \ref{thm:global} bound $S_{\rho^2}\ge J$ from above, and Theorem \ref{thm:unstable} gives encoders with $J=S_{\rho^2}>S^*_{\rho^2}$. If $J(h)=S^*_{\rho^2}$ under the conditions of Theorem \ref{thm:global}, then $S_{\rho^2}(h)=S^*_{\rho^2}$, so the uniqueness carries over.
\end{proof}

\begin{corollary}[What the predictor changes]\label{cor:pred}
Let $M\ge2$.
\begin{enumerate}
\item[(a)] For $\rho_1>\frac1{\sqrt2}$ the boundaries satisfy $\sqrt{\rstar(\rho_1^2)}<\rstar(\rho_1)$. For $\frac12<\rho_1\le\frac1{\sqrt2}$ only the identity predictor has an unstable region.
\item[(b)] Theorems \ref{thm:local} and \ref{thm:global} with $\kappa=\rho^2$ hold for every class of predictors that contains the linear maps, with the smallest loss over the class in place of $M-J$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) With $x=\rho_1$ the inequality $\rstar(x^2)<\rstar(x)^2$ is equivalent to $(2x^2-1)(2-x)^2<(2x-1)^2(2-x^2)$, and the difference of the two sides is $6(x-1)^3(x+1)<0$. For $x\le\frac1{\sqrt2}$ we have $\rstar(x^2)\le0$.
(b) The best predictor of a class leaves a loss of at least $M-J(h)$, and for $h=Uz$ a linear predictor attains it.
\end{proof}

So a learned predictor helps, but little if the latent variables are persistent: at $\rho_1=0.9$ the two boundaries are $0.6496$ and $0.6545$.

\begin{theorem}[Actions]\label{thm:act}
Let $z'=Fz+Ga+\xi$ with $(z,a)$ jointly normal and centred, $z$ and $z'$ standard normal in $\R^N$, and $\xi$ normal and independent of $(z,a)$. Let the predictor see $h(z)$ and $a$. Let $\kappa$ consist of the eigenvalues of $\Cov(Fz+Ga)$, all in $(0,1)$, and $M=N$. Then with $J(h)=\E\bigl|\E[h(z')\mid h(z),a]\bigr|^2$ in place of $S_\kappa$ the conclusions of Theorems \ref{thm:local}, \ref{thm:unstable} and \ref{thm:global} hold, with the encoders $Qz$, $Q$ orthogonal, as the best linear ones. In particular these are the only optima if $\kappa_N\ge\max(\kappa_1\kappa_2,2\kappa_1^2-\kappa_1)$.
\end{theorem}
\begin{proof}
Let $y=Fz+Ga$. Then $\E[h(z')\mid z,a]=\E[h(z')\mid y]$. If $z''=y+\xi'$ with an independent copy $\xi'$ of $\xi$, then
\[
J(h)\le\E\bigl|\E[h(z')\mid y]\bigr|^2=\E\langle h(z'),h(z'')\rangle,
\]
where $(z',z'')$ is normal with standard marginals and the cross-covariance $\Cov(y)$. Let $R$ be an orthogonal matrix that diagonalizes it. Then the right side is $S_\kappa(h(R\,\cdot))$, and $h(R\,\cdot)$ is in $\cF$ if and only if $h$ is. Equality holds if $h$ is injective, in particular for $Qz$ and for the encoders of Theorem \ref{thm:unstable}, which are diffeomorphisms for $M=N$. The rest is as for Theorem \ref{thm:pred}.
\end{proof}

The last condition is implied by the condition $\kappa_N>\kappa_1^2$ of \cite[Theorem 1]{control}.

\section{Numerical checks}

We computed the second variation on the space \eqref{eq:tangent} without the block form of Lemma \ref{lem:quad}, for Hermite degrees up to 5 for $(M,N)=(2,3),(1,3)$ and up to 3 for $(2,4),(3,4)$, with 60 random spectra each. Its sign agrees with the threshold. On five further spectra the null space has the expected dimension. For the encoders of Theorem \ref{thm:unstable} a quadrature confirms $S_\kappa(h)>\best$ for $\kappa=\rho$ and $\kappa=\rho^2$. The program is in the repository \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/small-gaussian-embeddings}.

\section{Scope}

The results concern exactly normal embeddings, exact population optima and normal latent variables. A finite weight of the SIGReg penalty and the dynamics of training are not covered, and no network was trained. Which nonlinear encoder is the best one if the linear ones fail is not determined. Between the conditions of Theorems \ref{thm:local} and \ref{thm:global} the best linear encoders are strict local optima, and we do not know in general whether they are global ones. For $M=N=2$ and the identity predictor they are global optima on a part of this range by \cite[Theorem 3]{fast}, and they are not just above the boundary if $\rho_1$ is large \cite{fast}. On the boundary itself our results make no statement. For $M=N=2$ the linear encoders are not local optima there if $\rho_1>0.863$ \cite{fast}. In the experiment of \cite{world} with $M<N$ all persistences are equal, and every subspace is equally good.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}